\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=160mm,textheight=242mm,headheight=14pt,headsep=6mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs}
\usepackage{tikz}
\usepackage{fancyhdr}
\usepackage{xurl}
\definecolor{ink}{HTML}{193849}
\definecolor{sea}{HTML}{006C71}
\definecolor{rust}{HTML}{AD431C}
\definecolor{ghost}{HTML}{9BAEB7}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea]{hyperref}
\hypersetup{pdftitle={Weak-Coupling Exponents for Decision Errors and Excess Risk in Belief Propagation},
  pdfauthor={Yusuke Watanabe},pdfsubject={Weak-coupling asymptotics for marginal decisions in Ising models},
  pdfkeywords={belief propagation, Ising model, loop calculus, Hamming risk, square lattice}}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}
\numberwithin{equation}{section}
\DeclareMathOperator{\atanh}{atanh}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\E}{\mathbb E}

\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\risk}{\mathcal E}
\newcommand{\mis}{\mathcal D}
\newcommand{\eps}{\varepsilon}
\newcommand{\cS}{\mathcal S}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\tikzset{
  edge/.style={draw=ink,line width=.95pt,line cap=round,line join=round},
  vertex/.style={circle,draw=ink,fill=white,inner sep=0pt,minimum size=4.9pt,line width=.9pt},
  root/.style={circle,draw=ink,fill=ink,inner sep=0pt,minimum size=7pt},
  branch/.style={rectangle,draw=rust,fill=rust,inner sep=0pt,minimum size=6.1pt},
  accent/.style={draw=sea,line width=1.65pt,line cap=round,line join=round},
  link/.style={draw=rust,line width=1.5pt,line cap=round}
}

\title{\bfseries\color{ink}Weak-Coupling Exponents for Decision Errors\\
and Excess Risk in Belief Propagation}
\author{Yusuke Watanabe}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For an Ising model on a finite graph, we determine how far a
marginal probability can lie from \(1/2\) when belief propagation
(BP) favors the less probable spin. Suppose \(|\tanh J_e|\le\eps\)
on every edge as \(\eps\downarrow0\). At a given vertex the marginal
error is \(O(\eps^d)\) and the margin of a wrong decision is
\(O(\eps^r)\). We express \(d\le r\) as minimum edge counts of
rooted subgraphs. For any prescribed coupling signs, suitable
relative strengths attain both bounds. A uniformly bounded
conditional density of the local field gives an excess Hamming
risk of \(O(\eps^{2r})\).

We apply these results to binary images with a zero-field Ising
prior on a finite square grid and independent Gaussian noise of
fixed positive variance. At the center of a full \(5\times5\)
patch, \(d=4\) and \(r=5\).
The marginal error bound gives \(O(\eps^8)\) excess risk. We obtain
\(A_o\eps^{10}+O(\eps^{11})\) at each pixel \(o\), uniformly in
image size. Each square avoiding \(o\), paired with an edge from
\(o\) to that square, defines a product of five edge weights.
For fixed relative strengths, \(A_o>0\) if and only if at least one
such product is nonzero. After five or more synchronous BP updates
from zero message fields, the tenth-order risk coefficient is the
same as at the fixed point.
\end{abstract}


\section{Introduction}\label{sec:intro}

Consider a pixel whose posterior probability of a positive spin
is \(0.80\). An estimate of \(0.75\) leaves the optimal binary
decision unchanged. At a second pixel, an estimate of \(0.499\)
in place of \(0.501\) reverses the decision. The extra probability
of error there is only \(0.002\). To evaluate a decision rule we
need to know how far from a tie such a reversal can occur and how
often the observations put a pixel in that range.

\paragraph{Decision margins on a general graph.}
Fix a vertex \(o\), called the root, in a finite Ising model.
Write \(p\) for the probability of a positive spin at \(o\) and
\(q\) for the BP estimate. Let \(|\tanh J_e|\le\eps\) for each
edge coupling \(J_e\). Three subgraphs determine the relevant
powers of \(\eps\). Let \(c\) be the length of a shortest cycle
through \(o\). Let \(\ell\) count the fewest edges in a cycle
avoiding \(o\) together with a path to it from \(o\). Let \(\tau\)
count the fewest edges in three edge-disjoint paths from \(o\)
to a common vertex, sharing only their endpoints. Theorem~\ref{thm:orders} gives
\[
 \begin{aligned}
 |p-q|&=O(\eps^d), & d&=\min(c,\ell),\\
 |p-1/2|&=O(\eps^r)\quad\text{on a reversal}, & r&=\min(\ell,\tau).
 \end{aligned}
\]
A cycle through the root contributes a term proportional to the BP
magnetization there. At a tie that term vanishes. The other two
subgraphs can still contribute, which explains why \(c\) drops out
of the second minimum.

On \(K_{2,3}\) the worst marginal error has order \(\eps^4\)
at every vertex. The largest reversal margin has order \(\eps^6\)
at a vertex of degree three and \(\eps^5\) at one of degree two.

\paragraph{From margins to risk.}
Fix all fields except the field at the root. The exact and BP
decisions switch at thresholds \(h_*\) and \(h_b\). They disagree
between these thresholds. The extra cost of the wrong decision is
zero at \(h_*\) and grows linearly to first order in the distance from
\(h_*\). Integrating against a smooth density gives a leading term
quadratic in \(h_b-h_*\).

For a binary image on a square grid, the usual margin argument
applied to a fourth-order probability error gives an
\(O(\eps^8)\) bound on excess Hamming risk. At the center of
a full \(5\times5\) patch the shortest path to a square avoiding
the pixel uses one edge, giving \(r=5\). Theorem~\ref{thm:grid} computes the resulting
\(\eps^{10}\) term under Gaussian observations. Its coefficient
depends on the signs and strengths of the nearby edges.

Section~\ref{sec:orders} states both theorems.
Section~\ref{sec:proof} proves the graph bounds.
Section~\ref{sec:risk} converts threshold displacements into risk.
Section~\ref{sec:grid} proves the grid expansion and examines early
stopping. The appendices give details of the examples.

\subsection{Relation to previous work}

\paragraph{Marginal decisions and loops.}
We study the state of largest one-site marginal probability, often called
a maximum posterior marginal (MPM) decision. For a binary model with a
single cycle \cite{aji,weis}, BP gives the correct decision at each
vertex on the cycle \cite[Corollary~3]{diagrams}.
A vertex off the cycle can behave differently
\cite[Theorem~6.3 and the following discussion]{thesis}.
The loop series of Chertkov and Chernyak \cite{cc} expresses the
partition function in terms of BP beliefs. Watanabe and Fukumizu
\cite[Section~6]{diagrams} treated one-site marginals and examples with
two cycles. In particular, their one-site formula
\cite[Theorem~3 and Corollary~1]{wf} already contains the cancellation
for a single cycle at a tie. Mori \cite[Lemmas~14--15]{mori}
developed expansions for general observables. We give a centered
derivation so that the parity constraint at the root is visible.
We then minimize the size of a contributing edge set and prove that
the resulting exponents are attained for each sign pattern.

Bounds on the accuracy of BP and on individual marginals can be
obtained from computation trees and self-avoiding walks
\cite{ihler,mooij}. We use a local comparison of this kind to make
a fixed-graph expansion uniform in the size of a grid. In a separate
direction, exact marginal recovery from derivatives of a two-cover
ratio is possible under suitable assumptions
\cite[Proposition~5.1]{recovery}. Our estimates use the ordinary
one-site BP belief and the couplings of the original graph.

\paragraph{Classification and risk.}
The comparison between a plug-in classifier and the Bayes rule is
classical. The eighth-order bound above uses the linear margin case
of Audibert and Tsybakov \cite[Lemma~5.1]{at}. Cabannes, Bach and
Rudi \cite[Lemma~2]{cbr} give a related comparison for finite outputs. Quadratic effects of
boundary displacement arise in the local calculation of Tumer and
Ghosh \cite[eqs.~(8)--(10)]{tg} and in asymptotic regret expansions
such as Samworth's \cite[Theorem~1]{sam}. Here the loop expansion determines
the displacement itself, including its sign and dependence on
the local fields.

\paragraph{Image restoration.}
Nishimori and Wong \cite[eqs.~(17)--(19)]{nw} compared the overlap
of a restored image with its source under different choices of prior
and channel. Yasuda, Kataoka and Tanaka \cite[eqs.~(40)--(47)]{ykt}
studied Gaussian observations on a square lattice and approximated
the noise-averaged squared error of a BP-based MPM rule for a fixed
image. For hard decisions in \(\{-1,1\}\), this squared error is four
times the Hamming loss. We average over the image and the observations
under a matched model, and subtract the risk of exact MPM decisions.
Related comparisons with optimal prediction concern mixture models
\cite[Theorem~7]{wain} and local BP in block models with side
information \cite[Theorem~2.3]{mx}.

\section{Model and main results}\label{sec:orders}

Let \(G=(V,E)\) be a finite undirected graph with a distinguished
vertex \(o\). We allow parallel edges, each with its own factor, and
exclude self-loops. We work on the component of \(o\) throughout.
The probability of a spin configuration \(s\in\{-1,1\}^V\) is
\begin{equation}\label{eq:model}
 \pi(s)=\frac{1}{Z}\exp\left(\sum_{i\in V}h_i s_i
                         +\sum_{e=ij\in E}J_e s_i s_j\right).
\end{equation}
The fields and couplings are finite and real. Put \(t_e=\tanh J_e\).
The true probability and magnetization at \(o\) are
\(p=\pi(s_o=1)\) and \(M=2p-1\).

\subsection{BP and the geometry of a decision}

Write \(\partial i\) for the set of edges incident to \(i\).
On an edge \(e=ij\), let \(u_{i\to j}^e\) be the field sent from \(i\)
to \(j\). Denote the field sent into \(i\) along \(f\) by
\(u_{f\to i}\). One synchronous sum-product update is
\begin{equation}\label{eq:update}
 (Fu)^e_{i\to j}=f_e\left(h_i+
             \sum_{f\in\partial i\setminus\{e\}}u_{f\to i}\right),
 \qquad f_e(z)=\atanh(t_e\tanh z).
\end{equation}
At the fixed point, set
\[
 U_i=h_i+\sum_{e\in\partial i}u_{e\to i},\qquad
 m_i=\tanh U_i,\qquad U=U_o,\quad m=m_o,\quad q=(1+m)/2.
\]
A positive message assigns positive weights to both spins.
Its field is half the log ratio of the weights for \(+1\) and
\(-1\). Initializing at zero gives the spins equal weight. We write \(U^{(k)},m^{(k)},q^{(k)}\)
for the estimates obtained from \(F^k(0)\).

A strict reversal means \(Mm<0\). To locate a reversal, keep every
parameter except \(h=h_o\) fixed. The two half log odds are
\[
 H(h)=\tfrac12\log\frac{p}{1-p}=h-h_*,
 \qquad U(h)=\tfrac12\log\frac{q}{1-q}.
\]
The affine form of \(H\) follows by conditioning
on \(s_o\), since the two unnormalized weights depend on \(h\) through
the factors \(e^{h}\) and \(e^{-h}\). We write \(h_b\) for the zero
of \(U(h)\) and \(\delta=h_b-h_*\) for the displacement.
A strict reversal occurs between \(h_*\) and \(h_b\)
when \(U\) is strictly increasing.

We first ensure that BP has a well-defined threshold. We also need
to control its slope when we compare finite iterations with the
fixed point. The proof is in Section~\ref{sec:proof}.

\begin{lemma}[Dependence on the root field]\label{lem:bp}
Assume \(|t_e|\le\eps<1\). Let \(\Delta\) be the maximum degree and let
\(\rho=\max\{\Delta-1,0\}\eps<1\). The map \(F\) is a contraction
in the sup norm, and
\begin{align}
 |U^{(k)}-U|&\le \Delta\atanh(\eps)\rho^k,\qquad k\ge1,
                                                        \label{eq:iter}\\
 |U'(h)-1|,\quad |(U^{(k)})'(h)-1|
      &\le\frac{\Delta\eps}{1-\rho}.                    \label{eq:slope}
\end{align}
For small enough \(\eps\) depending only on \(\Delta\), each of these
half log odds has a unique zero, with derivative between \(1/2\)
and \(3/2\) everywhere. All the zeros, including \(h_*\), have absolute
value at most \(\Delta\atanh\eps\).
\end{lemma}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
  \begin{scope}
    \draw[accent] (-1.12,0)--(0,.84)--(1.12,0)--(0,-.84)--cycle;
    \node[root,label=left:\(o\)] at (-1.12,0) {};
    \foreach \p in {(0,.84),(1.12,0),(0,-.84)} \node[vertex] at \p {};
    \node[font=\small\bfseries,text=ink] at (0,-1.39) {Cycle through \(o\)};
    \node at (0,-1.9) {\(c=4\)};
  \end{scope}
  \begin{scope}[shift={(4.75,0)}]
    \draw[link] (-1.52,0)--(-.35,0);
    \draw[accent] (-.35,0)--(.56,.84)--(1.47,0)--(.56,-.84)--cycle;
    \node[root,label=left:\(o\)] at (-1.52,0) {};
    \node[branch,label=below left:\(a\)] at (-.35,0) {};
    \foreach \p in {(.56,.84),(1.47,0),(.56,-.84)} \node[vertex] at \p {};
    \node[font=\small\bfseries,text=ink] at (0,-1.39) {Path to a cycle};
    \node at (0,-1.9) {\(\ell=1+4\)};
  \end{scope}
  \begin{scope}[shift={(9.5,0)}]
    \draw[accent] (-1.16,0)--(0,.84)--(1.16,0)--(0,-.84)--cycle;
    \draw[link] (-1.16,0)--(1.16,0);
    \node[root,label=left:\(o\)] at (-1.16,0) {};
    \node[branch,label=right:\(a\)] at (1.16,0) {};
    \foreach \p in {(0,.84),(0,0),(0,-.84)} \node[vertex] at \p {};
    \node[font=\small\bfseries,text=ink] at (0,-1.39) {Three paths};
    \node at (0,-1.9) {\(\tau=2+2+2\)};
  \end{scope}
\end{tikzpicture}
\caption{The three rooted subgraphs used in Theorem~\ref{thm:orders}.
The filled circle marks the root. A square marks the other vertex
of odd degree in the last two subgraphs. Only these last two can
contribute a leading term at a BP tie.}
\label{fig:supports}
\end{figure}

\subsection{The three lengths}

All lengths count edges. A cycle is simple and can have length two
when its edges are parallel. We use the following minima, with the
minimum of the empty set equal to \(\infty\).
\begin{itemize}
\setlength{\itemsep}{1pt}
\item \(c\) is the shortest length of a cycle through \(o\).
\item \(\ell\) is the minimum number of edges in a cycle avoiding \(o\) together
with a simple path from \(o\) to a vertex \(a\) of the cycle. The
path and the cycle meet only at \(a\).
\item \(\tau\) is the minimum number of edges in three nonempty simple paths
from \(o\) to a common vertex \(a\ne o\). The paths are edge-disjoint
and share only their endpoints.
\end{itemize}
Figure~\ref{fig:supports} illustrates these minima. Define
\begin{equation}\label{eq:dr}
                 d=\min(c,\ell),\qquad r=\min(\ell,\tau).
\end{equation}
Any two paths of a triple form a cycle through \(o\), so \(d\le r\).

\subsection{Sharp orders on a general graph}

Fix signs \(\xi_e\in\{-1,1\}\). Allow \(0\le\xi_e t_e\le\eps\) on each
edge and any finite fields, possibly depending on \(\eps\).
Compute the lengths on \(G\) even when some couplings vanish.
We set \(\eps^\infty=0\) and take empty suprema of errors to be zero.

\begin{mainthm}[Sharp orders of marginal and decision errors]\label{thm:orders}
For each fixed rooted graph and sign pattern, the following hold for
all sufficiently small \(\eps>0\).
\begin{enumerate}
\item Uniformly in these couplings and fields,
\begin{equation}\label{eq:unif}
  |M-m|\le C_G\eps^d,\qquad
  |M-m|\le C_G\bigl(|m|\eps^c+\eps^r\bigr).
\end{equation}
In particular \(Mm\le0\) implies
\(|M|+|m|\le 2C_G\eps^r\).
\item If \(d<\infty\), then
\(\sup |M-m|=\Theta_G(\eps^d)\). If \(r<\infty\), then
\begin{equation}\label{eq:sharp}
 \sup |h_b-h_*|=\Theta_G(\eps^r),\qquad
 \sup_{Mm<0}\min\{|m|,|M|\}=\Theta_G(\eps^r).
\end{equation}
The lower bounds hold for suitable fixed nonzero ratios
\(t_e/\eps\) with the prescribed signs.
\item If \(d=\infty\), then \(q=p\). If \(r=\infty\), then
\(\sgn m=\sgn M\), including ties. Here \(r=\infty\) exactly when \(G-o\) is a forest
and each component has at most two edges to \(o\).
\end{enumerate}
\end{mainthm}

We use magnetization units throughout the theorem, so
\(|p-q|=|M-m|/2\) and \(|p-1/2|=|M|/2\). The minimum in
\eqref{eq:sharp} requires both margins to be large in the same instance. Together with \eqref{eq:unif}, it gives the same sharp
order for either margin separately. The constants in this theorem may
depend on the graph. Theorem~\ref{thm:grid} will give a uniform
expansion on the square lattice.

The freedom to choose relative strengths matters. With four parallel
edges between two vertices, \(r=3\). For ratios \(t_e/\eps\) equal
to \(1,1,-1,-1\), the four triple products sum to zero. Thus the
third-order coefficient in \eqref{eq:general-K} vanishes for every
choice of fields.

\begin{example}[The choice of root matters]\label{ex:roots}
At a vertex of degree three in \(K_{2,3}\), removing the vertex
leaves a tree, and the three paths use all six edges. At a vertex of
degree two, deleting it leaves a four-cycle at distance one. Thus
the same graph realizes both \((d,r)=(4,6)\) and \((4,5)\).
Appendix~\ref{app:reversal} gives a strict sixth-order reversal
with all couplings positive, even as the contraction constant tends
to zero.
\end{example}

On a graph of finite girth \(g\), a vertex on a shortest cycle has
\(d=g\) and \(r\ge g+1\). Indeed, \(\ell\ge g+1\) and
\(2\tau\ge3g\) by adding the lengths of the three cycles in a triple.
A shortest cycle away from the root can instead give \(d=r\).

\subsection{Decisions and observations on a general graph}\label{sec:observations}

Suppose that a random spin vector \(S\) given observations \(Y\)
has posterior law \eqref{eq:model} with random fields and fixed
couplings. Let \(s_*\) and \(s_b\) denote the exact and BP decisions at the root,
each choosing the more probable spin under its marginal and \(+1\)
at a tie. We measure their disagreement and the extra risk of using BP,
\[
 \mis_o=\PP(s_b\ne s_*),\qquad
 \risk_o=\PP(s_b\ne S_o)-\PP(s_*\ne S_o).
\]
For Gaussian observations, draw \(S\) from the zero-field prior
\eqref{eq:model} and observe
\begin{equation}\label{eq:channel}
 Y_i=S_i+N_i,\qquad N_i\overset{\mathrm{iid}}{\sim} N(0,\sigma^2),
 \qquad 0<\sigma<\infty ,
\end{equation}
with noise independent of \(S\). Fix \(\sigma\) as \(\eps\downarrow0\).
The log likelihood ratio at \(i\) is \(2Y_i/\sigma^2\), so the posterior
retains the prior couplings and has fields \(h_i=Y_i/\sigma^2\).
Both rules use these parameters.

At zero coupling the fields are independent. Write \(\E_0\) for
expectation under this law. A single field \(X\) has distribution
and density at zero given by
\begin{equation}\label{eq:X}
 X\sim\tfrac12 N(\sigma^{-2},\sigma^{-2})
       +\tfrac12 N(-\sigma^{-2},\sigma^{-2}),\qquad
 f_\sigma=\frac{\sigma}{\sqrt{2\pi}}\exp\!\left(-\frac{1}{2\sigma^2}\right).
\end{equation}
The second normal parameter denotes the variance.

\subsection{Excess risk on a square grid}\label{sec:model-grid}

Let \(G\) be a finite subgraph of the nearest-neighbor square lattice
\(\Z^2\) with free boundary. Set \(t_e=\eps\alpha_e\) with
\(|\alpha_e|\le1\). We seek an expansion uniform in the image size.
The leading displacement depends only on nearby squares.
Write \(z_i=\tanh h_i\) and \(v_i=1-z_i^2\).
For each neighbor \(a\) of \(o\), consider the unit squares \(C\)
containing \(a\) and avoiding \(o\). There are at most two. For each
such square put
\begin{equation}\label{eq:weights}
 w_{aC}=\alpha_{oa}\prod_{e\in E(C)}\alpha_e,\qquad
 K_o=-2\sum_{a\sim o}\sum_{C\ni a,\ o\notin C}
                       w_{aC}\,z_a\prod_{i\in V(C)}v_i.
\end{equation}
Count each square once per attachment. Figure~\ref{fig:grid}
shows the two possible squares for one neighbor.

\begin{figure}[htbp]
\centering
\begin{minipage}[c]{.53\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \begin{scope}[x=1.24cm,y=1.24cm]
  \draw[draw=ghost!65,thin] (-1.34,-1)--(2.35,-1)
       (-1.34,0)--(2.35,0) (-1.34,1)--(2.35,1);
  \foreach \i in {-1,0,1,2}
     \draw[draw=ghost!65,thin] (\i,-1.29)--(\i,1.29);
  \fill[sea!10] (1,0) rectangle (2,1);
  \fill[sea!5] (1,0) rectangle (2,-1);
  \draw[accent] (1,0)--(1,1)--(2,1)--(2,-1)--(1,-1)--(1,0);
  \draw[accent] (1,0)--(2,0);
  \draw[link] (0,0)--(1,0);
  \foreach \p in {(1,1),(2,1),(1,-1),(2,-1)}
     \node[vertex] at \p {};
  \node[root,label=above left:\(o\)] at (0,0) {};
  \node[branch,label=above left:\(a\)] at (1,0) {};
  \node[vertex,label=above right:\(b\)] at (2,0) {};
  \node[sea] at (1.5,.5) {\(C_+\)};
  \node[sea] at (1.5,-.5) {\(C_-\)};
 \end{scope}
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.45\linewidth}
\caption{The two unit squares at the eastern neighbor \(a\)
that avoid the root \(o\). Each five-edge term uses \(oa\) and one
square. The two squares share \(ab\), so their contributions to
\(K_o\) need not be uncorrelated.}
\label{fig:grid}
\end{minipage}
\end{figure}

\begin{mainthm}[Tenth-order excess risk]\label{thm:grid}
Let \(h_b\) be the BP threshold at the fixed point or after any
\(k\ge5\) synchronous updates from zero message fields.
As \(\eps\downarrow0\), uniformly in all finite external fields,
\begin{equation}\label{eq:grid-delta}
                    h_b-h_*=\eps^5 K_o+O(\eps^6).
\end{equation}
Under the zero-field prior and Gaussian observations
\eqref{eq:channel} with any fixed \(\sigma>0\), the disagreement
probability and site excess risk satisfy
\begin{align}
 \mis_o&= f_\sigma\,\E_0|K_o|\,\eps^5+O(\eps^6),\label{eq:grid-mis}\\
 \risk_o&=\tfrac12 f_\sigma\,\E_0 K_o^2\,\eps^{10}
                              +O(\eps^{11}).\label{eq:grid-risk}
\end{align}
The remainders are uniform in the grid, the root, the edge
coefficients and the iteration count \(k\ge5\). The constants in
the risk and disagreement estimates may depend on \(\sigma\).
For fixed edge coefficients, the tenth-order risk coefficient
\(A_o=\tfrac12 f_\sigma\,\E_0 K_o^2\) is positive if and only if
some \(w_{aC}\ne0\).
\end{mainthm}

Equation~\eqref{eq:grid-coeff} below expresses \(\E_0 K_o^2\)
in terms of three one-dimensional integrals. It also quantifies
the effect of changing coupling signs.

\section{Proof of Theorem~\ref{thm:orders}}\label{sec:proof}

We first bound the response of BP to a change in the root field.
We then expand the error in edge sets and identify the sets that
survive at a BP tie. Finally we show that their leading coefficients
can be made nonzero for any prescribed signs.

\subsection{Field dependence and the one-site loop identity}

\begin{proof}[Proof of Lemma~\ref{lem:bp}]
The derivative of \(f_e\) has absolute value at most \(|t_e|\), since
\[
 f'_e(z)=t_e\,\frac{1-\tanh^2 z}{1-t_e^2\tanh^2 z}.
\]
Each message depends on at most \(\Delta-1\) other messages. Each fixed-point
message has absolute value at most \(\atanh\eps\), so contraction
from the zero vector proves \eqref{eq:iter}. Differentiating an
update with respect to \(h\) gives a direct term of norm at most
\(\eps\) and a linear term of operator norm at most \(\rho\).
Thus the message derivatives have norm at most \(\eps/(1-\rho)\)
at every iteration and at the fixed point. For the latter, the
implicit function theorem applies since \(I-DF\) is invertible.
Adding the incoming derivatives proves \eqref{eq:slope}.

The absolute differences of \(U,U^{(k)}\) from \(h\) are at most
\(\Delta\atanh\eps\). The same bound holds for \(H\), since it
holds for the half log odds given all other spins and the conditional
probabilities average to \(p\). These bounds and monotonicity give
the assertions about the zeros.
\end{proof}

We next express the difference \(M-m\) using the beliefs at a single
fixed point. The identity itself holds at any coupling strength.

For each vertex let \(b_i\) be the binary law of mean \(m_i\).
For \(e=ij\), put
\[
 x=\tanh(U_i-u^e_{j\to i}),\qquad
 y=\tanh(U_j-u^e_{i\to j}).
\]
The edge belief is
\[
 b_e(s,t)=\frac{(1+xs)(1+yt)(1+t_e st)}{4(1+t_e xy)}.
\]
Its marginal at \(i\) has mean \((x+t_e y)/(1+t_e xy)=m_i\)
by \eqref{eq:update}, and similarly at \(j\). Set
\(\chi_i=s_i-m_i\), \(V_i=1-m_i^2\), and
\(F_i(j)=\E_{b_i}[\chi_i^j]\).

\begin{lemma}[One-site loop identity]\label{lem:loop}
Define \(\kappa_e=\operatorname{Cov}_{b_e}(s_i,s_j)/(V_iV_j)\).
Uniformly in the fields,
\begin{equation}\label{eq:kappa}
 \kappa_e=
 \frac{t_e(1+t_e xy)^2}{(1-t_e^2 x^2)(1-t_e^2 y^2)}
 =t_e+O(\eps^2).
\end{equation}
For \(A\subseteq E\) let \(\deg_A(i)\) be the degree in \(A\)
and \(\kappa_A=\prod_{e\in A}\kappa_e\). Then
\begin{align}
 \Lambda&=\sum_{A\subseteq E}\kappa_A\prod_{i\in V}F_i(\deg_A(i))>0,
                                                          \label{eq:den}\\
 (M-m)\Lambda&=\sum_{A\subseteq E}\kappa_A F_o(\deg_A(o)+1)
                           \prod_{i\ne o}F_i(\deg_A(i)).     \label{eq:num}
\end{align}
\end{lemma}

\begin{proof}
The edge table gives covariance
\(t_e(1-x^2)(1-y^2)/(1+t_e xy)^2\) and variance
\(V_i=(1-x^2)(1-t_e^2y^2)/(1+t_e xy)^2\).
This yields \eqref{eq:kappa}. A binary table with fixed one-site
marginals has one free parameter, so
\(b_e/(b_i b_j)=1+\kappa_e \chi_i \chi_j\), as can also be checked
in the four cells. The joint law \eqref{eq:model} is proportional to
\begin{equation}\label{eq:product}
 \prod_i b_i(s_i)\prod_{e=ij}\frac{b_e(s_i,s_j)}{b_i(s_i)b_j(s_j)}
        =\prod_i b_i(s_i)\prod_{e=ij}(1+\kappa_e \chi_i \chi_j).
\end{equation}
Indeed, on the left the exponent at \(i\) has coefficient
\(U_i-\sum_{e\in\partial i}u_{e\to i}=h_i\), and each interaction
is \(J_e\). Expanding the product under the independent laws \(b_i\)
gives its normalization \(\Lambda\), which is positive. Inserting \(\chi_o\)
gives \eqref{eq:num}. This is the centered form of the one-site
expansion in \cite[Theorem~3]{wf}.
\end{proof}

\subsection{Minimum supports}

For a nonempty edge set, its support consists of its edges and their
endpoints. Write \(V(A)\) for those endpoints. We will use
\begin{equation}\label{eq:mom}
 F_i(0)=1,\quad F_i(1)=0,\quad F_i(2)=V_i,\quad
 F_i(3)=-2m_iV_i .
\end{equation}
All the \(F_i(j)\) are polynomials in \(m_i\) with absolute value at
most \(2^j\) on \([-1,1]\). If \(j\) is odd, \(F_i(j)\) is divisible
by \(m_i\). At \(m_i=0\) every even moment equals one.

\begin{lemma}[Root parity]\label{lem:parity}
Consider edge sets \(A\) satisfying
\begin{equation}\label{eq:constraints}
 \deg_A(o)\ge1,\qquad \deg_A(i)\ne1\quad (i\ne o).
\end{equation}
The minimum of \(|A|\) is \(d\). The minimizers are exactly the
cycles through \(o\) and paths to cycles with \(d\) edges in total.
If \(\deg_A(o)\) must also be odd, the minimum is \(r\).
Its minimizers are exactly the paths to cycles and triples of paths
with \(r\) edges in total. An empty family has minimum \(\infty\).
\end{lemma}

\begin{proof}
We can discard components disjoint from \(o\). If removing \(o\)
from its component leaves a cycle, a shortest path from \(o\) to
that cycle supplies a subgraph of the second type. Suppose instead
that the remaining graph is a forest. Each tree receives at least
two edges from the root. Otherwise it would have a vertex of degree
one in \(A\), including the case of a one-vertex tree.
Two attachment edges and the unique tree path between their endpoints
give a cycle through \(o\).

If the root degree is odd, some tree receives at least three edges.
Choose three and take the median of their endpoints in the tree,
that is, the common vertex of the three pairwise tree paths.
The three paths from the root to the median have disjoint interiors
and distinct edges. When two endpoints coincide, the repeated
endpoint is the median and the corresponding two paths consist of
individual edges. The three endpoints may also all coincide.
Conversely, every listed shape satisfies the corresponding degree
conditions. For a minimizer the extracted subgraph must therefore
be the whole edge set.
\end{proof}

\begin{corollary}[Ties at arbitrary coupling strength]\label{cor:ties}
If \(r=\infty\), then \(m=0\) implies \(M=0\) at every positive BP
fixed point for arbitrary finite fields and couplings.
\end{corollary}

\begin{proof}
At \(m=0\), every term in \eqref{eq:num} with even root degree
vanishes. Lemma~\ref{lem:parity} excludes all remaining supports,
and \(\Lambda>0\). This argument requires no contraction.
\end{proof}

We return to weak coupling to control the error away from a tie.

\begin{proof}[Proof of the uniform bounds in Theorem~\ref{thm:orders}]
Every nonzero summand of \eqref{eq:num} satisfies
\eqref{eq:constraints}. The number of terms is fixed, and
\eqref{eq:kappa} and the moment bounds give \(\Lambda=1+O_G(\eps)\).
The first bound in \eqref{eq:unif} follows from
Lemma~\ref{lem:parity}. An odd root degree costs at least \(r\)
edges. For even root degree, \(F_o(\deg_A(o)+1)\) contains a factor
\(m\) with bounded quotient. Such terms contain either a cycle
through the root or a path to a cycle, and \(\ell\ge r\).
This gives the second bound. If \(Mm\le0\), the absolute difference
is \(|M|+|m|\). Moving the term \(C_G\eps^c|m|\) to the left proves
the claim after reducing \(\eps\) if necessary.

At a BP tie, \(M=\tanh(h_b-h_*)\), so
\(|h_b-h_*|=O_G(\eps^r)\) when \(r\) is finite.
If \(r=\infty\), the same argument forces \(M=m=0\) whenever
\(Mm\le0\). The absence of both types of odd-root support is
equivalent to the forest and attachment condition by the proof of
Lemma~\ref{lem:parity}. Finally, when \(d=\infty\), the numerator
is identically zero. Zero couplings simply remove the summands
containing the corresponding edges.
\end{proof}

\subsection{The leading terms and sharpness}

Write \(t_e=\eps\alpha_e\), with \(|\alpha_e|\le1\), and put
\[
 z_i=\tanh h_i,\qquad v_i=1-z_i^2,\qquad
 \alpha_A=\prod_{e\in A}\alpha_e .
\]
We allow zero coefficients in all expansions. For finite \(d\), let
\(\cS_d\) be the set of minimizers in the first part of
Lemma~\ref{lem:parity}. Mark a cycle through \(o\) at \(w(A)=o\).
For a path to a cycle mark its attachment vertex \(w(A)=a\).
For finite \(r\), let \(\mathcal T_r\) be the minimizers with odd
root degree. On a triple of paths mark their common endpoint
\(w(A)=a\) opposite \(o\). In both families each edge set is counted
once, regardless of path ordering or cycle orientation.

\begin{proposition}[Leading coefficients]\label{prop:leading}
When \(d\) is finite, the magnetization error satisfies
\begin{equation}\label{eq:general-M}
 M-m=-2\eps^d\sum_{A\in\cS_d}\alpha_A z_{w(A)}
                              \prod_{i\in V(A)}v_i
                     +O_G(\eps^{d+1}).
\end{equation}
When \(r\) is finite, the signed displacement \(\delta=h_b-h_*\)
satisfies
\begin{align}
 \delta&=\eps^r K+O_G(\eps^{r+1}),\label{eq:general-delta}\\
 K&=-2\sum_{A\in\mathcal T_r}\alpha_A z_{w(A)}
                      \prod_{i\in V(A)\setminus\{o\}}v_i .\label{eq:general-K}
\end{align}
The remainders are uniform in the fields and the coefficients
\(\alpha_e\).
\end{proposition}

\begin{proof}
All messages are \(O(\eps)\), whence \(m_i=z_i+O_G(\eps)\)
uniformly. On each minimum support in \(\cS_d\), exactly one
moment in \eqref{eq:num} is a third moment, at the marked vertex.
The others on that support are second moments. Using
\eqref{eq:kappa}, \eqref{eq:mom} and \(\Lambda=1+O_G(\eps)\) proves
\eqref{eq:general-M}.

Now evaluate \eqref{eq:num} at \(h=h_b\). Every even root degree
gives zero. On each remaining minimum support the root contributes
either \(F_o(2)\) or \(F_o(4)\), both equal to one. Again the marked
vertex supplies the unique third moment. It follows that
\(M(h_b)=\eps^r K+O_G(\eps^{r+1})\). Since
\(\delta=H(h_b)=\atanh M(h_b)\), taking the inverse hyperbolic
tangent preserves this leading term.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:orders}]
Set all \(z_i=1/3\) in \eqref{eq:general-M}, and set all
\(z_i=1/3\) for \(i\ne o\) in \eqref{eq:general-K}. Each coefficient
under consideration is a nonzero polynomial in the \(\alpha_e\).
Indeed, distinct edge sets yield distinct monomials with nonzero
coefficients. Their product cannot vanish throughout the open box
\(0<\xi_e\alpha_e<1\). Thus a single choice of ratios realizes all
the applicable nonzero leading coefficients. This proves the lower
bounds for \(|M-m|\) and \(|\delta|\), with the root field set as
appropriate in each case.

For finite \(r\), take \(h=(h_*+h_b)/2\) with these ratios and
nonroot fields. The two signs are strictly opposite for all
sufficiently small \(\eps\). We have \(|H|=|\delta|/2\), and
\(|U|\ge|\delta|/4\) by Lemma~\ref{lem:bp}. Since
\(\tanh x\sim x\) at zero, both margins are bounded below by a
positive constant times \(\eps^r\). This proves \eqref{eq:sharp}.
\end{proof}

\section{From a displaced threshold to excess risk}\label{sec:risk}

We use the general posterior model of Section~\ref{sec:observations}
with \(|t_e|\le\eps\) for sufficiently small \(\eps\). The conditional
probability of error for a decision \(s\) at the root is
\((1-sM)/2\). The cost of reversing the optimal decision is therefore
\(|M|\), giving
\begin{equation}\label{eq:risk}
 \risk_o=\E\bigl[|M|\one_{\{s_b\ne s_*\}}\bigr].
\end{equation}
The total excess risk is the sum of the site risks, regardless of
dependence among the decisions.

\subsection{A conditional integral}

Fix the nonroot fields \(\mathbf h_{-o}\). Suppose that the conditional
law of \(h=h_o\) has density \(f(\,\cdot\mid\mathbf h_{-o})\).
Write \(L=|\delta|\) and \(\eta=\sgn\delta\). By
Lemma~\ref{lem:bp}, disagreement occurs precisely between the
thresholds, up to events of probability zero. Along that interval
\(|M(h_*+\eta u)|=\tanh u\) for \(0\le u\le L\). Figure~\ref{fig:cost} shows why integrating
the cost contributes one more power of \(L\). In particular,
\begin{align}
 \mis_o&=\E\int_0^L f(h_*+\eta u\mid\mathbf h_{-o})\,du,
                                                        \label{eq:disc-int}\\
 \risk_o&=\E\int_0^L \tanh u\, f(h_*+\eta u\mid\mathbf h_{-o})\,du.
                                                        \label{eq:risk-int}
\end{align}
These identities also hold with the zero of \(U^{(k)}\) as the BP
threshold for a rule based on \(k\) iterations.

\begin{figure}[htbp]
\centering
\begin{minipage}[c]{.53\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \begin{scope}[x=1.22cm,y=1.04cm]
  \fill[sea!14] (0,0) -- plot[domain=0:2.45,samples=45]
          (\x,{2.05*tanh(.53*\x)}) --(2.45,0)--cycle;
  \draw[->,draw=ink] (-1.1,0)--(4.42,0) node[right] {\(h\)};
  \draw[densely dashed,draw=rust] (2.45,0)--(2.45,2.18);
  \draw[accent] plot[domain=-.55:4.05,samples=55]
          (\x,{2.05*tanh(.53*\x)});
  \node[sea] at (1.1,2.17) {\(\tanh(h-h_*)\)};
  \node[root] at (0,0) {};
  \node at (.115,-.41) {\(h_*\)};
  \node[branch,label=below:\(h_b\)] at (2.45,0) {};
  \node[sea] at (1.57,.52) {\(\log\cosh\delta\)};
 \end{scope}
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.45\linewidth}
\caption{Extra conditional loss when \(h_*<h_b\).
Only the shaded interval contributes to the excess risk. Before
weighting by the density of \(h\), the area is
\(\log\cosh(h_b-h_*)\), asymptotic to \((h_b-h_*)^2/2\).}
\label{fig:cost}
\end{minipage}
\end{figure}

\begin{corollary}[A bounded conditional density]\label{cor:risk}
If the conditional density is bounded by \(B\) uniformly for small
\(\eps\), fixed point BP on a fixed graph satisfies
\[
 \mis_o\le B\,\E L=O_G(B\eps^r),\qquad
 \risk_o\le \tfrac12 B\,\E L^2=O_G(B\eps^{2r}).
\]
Both errors vanish for \(r=\infty\).
\end{corollary}

\begin{proof}
Use \(\tanh u\le u\) in \eqref{eq:risk-int} and apply
Theorem~\ref{thm:orders} to \(L\).
\end{proof}

The margin argument for plug-in classifiers gives another
interpretation. For small \(x>0\),
\(\PP(|M|\le x)\le2B\atanh x=O(Bx)\).
Using only \(\sup|p-q|=O_G(\eps^d)\) gives a bound of order
\(\eps^{2d}\). The function
\(\widetilde q(h)=(1+\tanh(h-h_b))/2\) induces the same decision
as \(q\), and \(|\widetilde q-p|\le L/2\).
This yields the exponent \(2r\) by the same margin argument.
The integral gives access to its coefficient. A channel with atoms
at the threshold requires separate analysis.

\subsection{Gaussian observations}

For the channel \eqref{eq:channel} on an arbitrary graph, the root
density at a tie has a simple limit. The next lemma lets us read
the leading risk coefficient directly from the displacement.
This will leave only the graph calculation for the square grid.

\begin{lemma}[A local coefficient for Gaussian observations]\label{lem:transfer}
Assume the zero-field prior and channel \eqref{eq:channel} on graphs
of bounded degree with \(|t_e|\le\eps\). Suppose the BP half log odds
is increasing with a unique zero, that \(|h_b|+|h_*|=O(\eps)\), and
that uniformly in the fields
\[
                  \delta=\eps^j K+O(\eps^{j+1}),\qquad j\ge1 .
\]
Here \(j\) is fixed and \(K\) is a bounded function of nonroot fields
on a deterministic set of bounded size. Then
\begin{align}
 \mis_o&=f_\sigma\,\E_0|K|\,\eps^j+O(\eps^{j+1}),\label{eq:disc-gauss}\\
 \risk_o&=\tfrac12 f_\sigma\,\E_0 K^2\,\eps^{2j}
                            +O(\eps^{2j+1}).\label{eq:risk-gauss}
\end{align}
For each fixed \(\sigma>0\), uniform bounds in the hypotheses give
uniform remainders.
\end{lemma}

\begin{proof}
Conditionally on \(\mathbf h_{-o}\), the field \(h\) is a mixture
of the two normals in \eqref{eq:X}, with weights depending on
\(\mathbf h_{-o}\). Both normal densities have value \(f_\sigma\) at
zero and bounded derivatives. Hence \(f=f_\sigma+O(\eps)\) throughout
the interval between the thresholds, uniformly in the conditioning.
The integrals in \eqref{eq:disc-int} and \eqref{eq:risk-int} are
therefore
\[
    f_\sigma L+O(\eps L),\qquad
    \tfrac12 f_\sigma L^2+O(\eps L^2+L^4),
\]
respectively, since \(\int_0^L\tanh u\,du=\log\cosh L\).
Substitution gives the stated expansions with expectation under the
actual field law.

It remains to replace that expectation by \(\E_0\) in the leading
terms. Delete from the prior all edges incident to the vertices
used by \(K\). The number deleted is bounded, say by \(b\).
The ratio of the two spin probabilities lies between
\(\exp(-2b\atanh\eps)\) and \(\exp(2b\atanh\eps)\), accounting for
both the weight and the normalization. Under the modified prior
the specified spins are independent and fair. The observation
channel is unchanged, so the expectations of \(|K|\) and \(K^2\)
change by \(O(\eps)\). This proves the claim.
\end{proof}

For every fixed graph with finite \(r\), Proposition~\ref{prop:leading}
gives the hypotheses for \(j=r\). For any prescribed edge signs we
can choose fixed ratios as in the proof of Theorem~\ref{thm:orders}
so that \(K\) is nonzero on an open set of fields. Since the density
in \eqref{eq:X} is everywhere positive, both coefficients are then
positive. The powers \(\eps^r\) and \(\eps^{2r}\) are therefore
sharp for disagreement and excess risk on any such graph.

Any fixed positive ratios \(\alpha_e\) suffice. When all nonroot fields are positive,
every term in \eqref{eq:general-K} is strictly negative. Thus on
\(K_{2,3}\) with equal positive couplings the excess risk has order
\(\eps^{12}\) at the two degree-three vertices and order \(\eps^{10}\)
at the other three. On the square lattice we can decide positivity
even for mixed signs.

\section{The square lattice}\label{sec:grid}

To prove Theorem~\ref{thm:grid} we need a bound that is uniform
in the number of pixels. We first show that changes beyond five
steps affect the root thresholds only at order six. On the resulting
small graph we can identify the five-edge terms and compute the
second moment of their sum.

\subsection{A uniform reduction to a fixed neighborhood}

A direct use of the loop expansion on the whole graph would leave
constants depending on its size. We first localize both thresholds.
Let \(G_5\) be the induced subgraph on vertices at graph distance at
most five from \(o\), with the inherited fields and interactions.
It has at most \(1+4(1+2+3+4+5)=61\) vertices.

\begin{lemma}\label{lem:local}
Restricting the model to \(G_5\) changes both the exact threshold
and the fixed point BP threshold by \(O(\eps^6)\), uniformly over
the graphs and parameters of Theorem~\ref{thm:grid}.
\end{lemma}

\begin{proof}
We give the exact recursion behind the self-avoiding tree comparison
of \cite[Theorem~2]{ihler}. At a vertex \(i\), order its incident
edges. The half log odds equals its field plus half the log ratio
of two partition functions on the graph with \(i\) deleted.
In the numerator each neighbor field is shifted by \(+J_e\), and
in the denominator by \(-J_e\). Change the signs from minus to
plus in order, one edge at a time. For \(e=ij\), let \(H_j^{[e]}\)
be the exact half log odds at \(j\) in the smaller graph, with
earlier shifts positive, later shifts negative, and the current
shift omitted. If \(\nu\) is this intermediate law, the contribution
to the telescoping sum is
\[
 \frac12\log
 \frac{\E_\nu e^{J_e s_j}}{\E_\nu e^{-J_e s_j}}
       =\atanh(t_e\tanh H_j^{[e]})=f_e(H_j^{[e]}).
\]
Recursion deletes the current vertex at each step and keeps all
previous shifts that apply to surviving vertices.

Use matching orders in the two graphs. Every vertex reached at
depth less than five has all its original neighbors inside \(G_5\).
Thus the recursion trees agree through depth five, with identical
inherited shifts. At a depth-five vertex at most three edges remain
after deleting the predecessor. Each half log odds differs
from the common shifted field by at most \(3\atanh\eps\).
The discrepancy is at most \(6\atanh\eps\), and propagating up each
edge multiplies it by at most \(\eps\). There are at most
\(4\cdot3^4\) vertices at depth five. Hence the exact root half log
odds changes by at most
\[
            4\cdot3^4\,\eps^5\,6\atanh\eps=O(\eps^6).
\]
For BP, unfold \eqref{eq:update} to depth five. Vertices may be
revisited, but the incoming edge is excluded at each step. The same
branch count and depth-five cavity field estimate apply. The two
root functions therefore change uniformly by \(O(\eps^6)\).
The exact slope is one and the BP slope is at least \(1/2\) for all
sufficiently small \(\eps\), proving the threshold bounds.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:grid}}

\begin{proof}
On \(G_5\), every cycle has at least four edges. Thus \(\ell\ge5\),
with equality precisely when an edge joins \(o\) to a unit square
avoiding \(o\). A triple of paths needs at least
seven edges. Indeed, each pair has total length at least four,
so equality at six would force all three paths to have length two.
Two distinct lattice vertices have at most two common neighbors.

If \(r(G_5)=5\), Proposition~\ref{prop:leading} gives
\eqref{eq:grid-delta} on \(G_5\). Each minimum support contributes
one at the root, \(-2z_a v_a\) at the attachment and \(v_i\)
at each of the other three vertices. If \(5<r(G_5)<\infty\),
the sum in \eqref{eq:weights} is empty and Theorem~\ref{thm:orders}
gives \(\delta=O(\eps^6)\). If \(r(G_5)=\infty\), the same theorem
gives coincident thresholds. Thus \eqref{eq:grid-delta} holds in
all cases, uniformly since there are only finitely many rooted
graphs \(G_5\) and the bounds on each are uniform in the parameters.
All the five-edge configurations remain in \(G_5\), so
Lemma~\ref{lem:local} proves the fixed point assertion on \(G\).

For \(k\ge5\), \eqref{eq:iter} gives
\[
        |U^{(k)}-U|\le4\atanh(\eps)(3\eps)^k=O(\eps^6).
\]
The slope bound in \eqref{eq:slope} transfers the same estimate to
the zeros. This proves \eqref{eq:grid-delta} for the finite iterates.
Since \(K_o\) is bounded and local, Lemma~\ref{lem:transfer} with
\(j=5\) yields \eqref{eq:grid-mis} and \eqref{eq:grid-risk}.

It remains to characterize positivity. Denote the two possible weights at \(a\)
by \(w_{a+},w_{a-}\), in either order, setting missing weights to
zero. The subscripts indicate the two sides of the line through
\(o,a\), independent of the signs of the couplings. For \(X\) as in \eqref{eq:X}, put
\begin{equation}\label{eq:mu}
 V_X=1-\tanh^2 X,\qquad
 \mu_1=\E V_X,\qquad \mu_2=\E V_X^2,\qquad
 \gamma=\E[(1-V_X)V_X^2].
\end{equation}

We claim that
\begin{equation}\label{eq:grid-coeff}
 \E_0 K_o^2=4\gamma\mu_2\sum_{a\sim o}
 \left[\mu_2^2(w_{a+}^2+w_{a-}^2)+2\mu_1^4 w_{a+}w_{a-}\right].
\end{equation}
In \(\E_0 K_o^2\), cross terms from distinct neighbors vanish. Their product is odd in one attachment field,
while all variance factors are even. For a fixed \(a\) the two
squares, when present, share precisely \(a\) and \(b=2a-o\), as
shown in Figure~\ref{fig:grid}. The expectation from these vertices
is \(\E_0(z_a^2v_a^2)\E_0(v_b^2)=\gamma\mu_2\). The remaining
vertices yield \(\mu_2^2\) for the square of a term and \(\mu_1^4\)
for a cross product. This proves \eqref{eq:grid-coeff}.

Finally, \(V_X\) is nonconstant, so \(\mu_2>\mu_1^2\). The smaller
eigenvalue of the quadratic form in each pair of weights is
\(\mu_2^2-\mu_1^4>0\). Since \(\gamma\mu_2>0\), the positivity
criterion follows.
\end{proof}

\subsection{Interior pixels and the effect of signs}\label{sec:interior}

At a pixel with all eight configurations present and
\(\alpha_e=1\) on their edges, \eqref{eq:grid-coeff} gives
\begin{equation}\label{eq:bulk}
 \risk_o=A_+\,\eps^{10}+O(\eps^{11}),\qquad
 A_+=16 f_\sigma\gamma\mu_2(\mu_2^2+\mu_1^4).
\end{equation}
Keep the magnitudes fixed and choose the signs so that at each
neighbor the two square products have opposite signs. One can
flip one outer edge per pair, choosing an edge that belongs to
no other square in the sum. The new coefficient \(A_-\) satisfies
\begin{equation}\label{eq:ratio}
              \frac{A_-}{A_+}
                 =\frac{\mu_2^2-\mu_1^4}{\mu_2^2+\mu_1^4}.
\end{equation}

For example, at \(\sigma=2\) the density in \eqref{eq:X} gives
\(f_\sigma\simeq0.70413\). For the moments, integrate
\((1-\tanh^2 x)^j\) against
\(f_\sigma e^{-\sigma^2 x^2/2}\cosh x\) for \(j=1,2,3\) and
subtract the third moment from the second to obtain \(\gamma\).
Numerical quadrature gives
\[
  \mu_1\simeq0.79595,\quad \mu_2\simeq0.67639,\quad
  \gamma\simeq0.07949,\qquad A_+\simeq0.52022,\quad A_-\simeq0.03401 .
\]
Thus the signed pattern retains about \(6.54\%\) of the original
tenth-order coefficient.

Let \(\risk_o^{(k)}\) denote the excess risk after \(k\) synchronous
updates from zero and \(\risk_o\) the fixed point risk.
Figure~\ref{fig:finite} compares the prediction with five updates
at finite coupling for a root attached to a single square. Only one
term contributes to \eqref{eq:weights}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
 \begin{scope}[x=1.1cm,y=1.1cm,shift={(-4.45,.95)}]
  \draw[link] (0,0)--(1,0);
  \draw[accent] (1,0)--(1,1)--(2,1)--(2,0)--cycle;
  \node[root,label=below:\(o\)] at (0,0) {};
  \node[branch,label=below:\(a\)] at (1,0) {};
  \node[vertex,label=above:\(b\)] at (1,1) {};
  \node[vertex,label=above:\(c\)] at (2,1) {};
  \node[vertex,label=below:\(d\)] at (2,0) {};
 \end{scope}
 \begin{scope}[x=25cm,y=2cm]
  \foreach \y/\v in {0.2/0.03464,0.6/0.03468,1.0/0.03472,1.4/0.03476} {
    \draw[draw=ghost!40,thin] (0,\y)--(.31,\y);
    \node[left] at (0,\y) {\(\v\)};
  }
  \draw[ink] (0,1.8)--(0,0)--(.31,0);
  \foreach \x in {0,0.05,0.10,0.15,0.20,0.25,0.30} {
    \draw[ink] (\x,0)--(\x,-0.03) node[below] {\(\x\)};
  }
  \node[right] at (.31,0) {\(\eps\)};
  \node[anchor=south west] at (0,1.8) {\(\risk_o^{(5)}/\eps^{10}\)};
  \draw[dashed,rust,line width=.85pt] (0,0.1945135)--(.31,0.1945135);
  \node[rust,above] at (.246,0.1945135) {Limit};
  \draw[sea,line width=.85pt] plot[mark=*,mark size=1.65pt] coordinates {
   (.025,0.2247630) (.05,0.3135298) (.10,0.6399346)
   (.15,1.0814644) (.20,1.4826025) (.25,1.6229412)
   (.30,1.2166648)};
 \end{scope}
\end{tikzpicture}
\caption{A single square with a pendant root. Points show the scaled
excess risk after five synchronous updates at \(\sigma=2\) and
\(t_e=\eps\). The dashed line is \(2f_\sigma\gamma\mu_2^3\simeq
0.03463945\). The vertical scale is expanded to show the deviation
from the limit. Appendix~\ref{app:numerics} gives the quadrature.}
\label{fig:finite}
\end{figure}

\subsection{When the tenth-order coefficient vanishes}\label{sec:ladder}

On six pixels the effect of stopping early depends on the choice of pixel.
\begin{figure}[htbp]
\centering
\begin{minipage}[c]{.54\linewidth}
\centering
\begin{tikzpicture}[x=1.17cm,y=1.02cm,font=\small]
 \draw[draw=ghost,thin] (0,1)--(0,0)--(1,0);
 \draw[accent] (1,1)--(2,1)--(2,0)--(1,0)--cycle;
 \draw[link] (0,1)--(1,1);
 \node[root,label=above:\(o\)] at (0,1) {};
 \node[branch,label=above:\(a\)] at (1,1) {};
 \foreach \p in {(2,1),(1,0),(2,0),(0,0)} \node[vertex] at \p {};
 \node[text=ink] at (1,-.7) {Corner, \(r=5\)};
 \begin{scope}[shift={(3.5,0)}]
  \draw[accent] (1,1)--(0,1)--(0,0)--(1,0)--(2,0)--(2,1)--(1,1);
  \draw[link] (1,1)--(1,0);
  \node[root,label=above:\(o\)] at (1,1) {};
  \node[branch,label=below:\(a\)] at (1,0) {};
  \node[vertex,label=left:\(u\)] at (0,1) {};
  \node[vertex,label=left:\(u'\)] at (0,0) {};
  \node[vertex,label=right:\(w\)] at (2,1) {};
  \node[vertex,label=right:\(w'\)] at (2,0) {};
  \node[text=ink] at (1,-.7) {Middle, \(r=7\)};
 \end{scope}
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.45\linewidth}
\centering\small
\begin{tabular}{@{}lcc@{}}
\toprule
BP estimate & Corner & Middle\\
\midrule
5 updates & 10 & 12\\
6 updates & 10 & 14\\
7 or more & 10 & 14\\
Fixed point & 10 & 14\\
\bottomrule
\end{tabular}
\end{minipage}
\caption{Minimum supports at a tie and excess risk exponents
on a \(2\times3\) grid with \(\alpha_e=1\). In the middle column
six updates give the correct exponent but more than nine times
the fixed point coefficient.}
\label{fig:ladder}
\end{figure}

\begin{proposition}[Six pixels]\label{prop:ladder}
On the \(2\times3\) grid with \(\alpha_e=1\) and any fixed
\(\sigma>0\) in \eqref{eq:channel}, the excess risks at the BP fixed point are
\begin{equation}\label{eq:six}
 \risk_o=
 \begin{cases}
  2 f_\sigma\gamma\mu_2^3\eps^{10}+O(\eps^{11})
                         &\text{at a corner},\\
  2 f_\sigma\gamma\mu_2^4\eps^{14}+O(\eps^{15})
                         &\text{in the middle column}.
 \end{cases}
\end{equation}
The same expansions hold after \(k\ge5\) updates at a corner and
\(k\ge7\) in the middle column. In the middle column,
\(\risk_o^{(5)}=\Theta(\eps^{12})\) and
\(9<\lim_{\eps\downarrow0}\risk_o^{(6)}/\risk_o<\infty\).
\end{proposition}

\begin{proof}
A corner reaches one square avoiding it, via a single edge. This
gives the first line by Theorem~\ref{thm:grid}. Deleting a middle
vertex \(o\) leaves a path. The only triple from \(o\) consists of
the edge to the opposite middle vertex \(a\) and the two length-three
paths to \(a\) in Figure~\ref{fig:ladder}. Hence
\(\ell=\infty\), \(r=\tau=7\). Proposition~\ref{prop:leading} gives
\[
 \delta=\eps^7 K+O(\eps^8),\qquad
 K=-2z_a\prod_{i\ne o}v_i,\qquad \E_0 K^2=4\gamma\mu_2^4.
\]
Lemma~\ref{lem:transfer} gives the second line of \eqref{eq:six}.
For \(k\ge7\), \eqref{eq:iter} and \eqref{eq:slope} bound the
distance from the fixed point threshold by \(O(\eps^8)\), so the
same calculation applies.

For the two earlier stops, the first omitted term is a sum over
nonbacktracking walks of length \(k+1\). At \(k=5\) this term
dominates the fixed point displacement. At \(k=6\) both have
order seven, so their coefficients must be combined before squaring.
Appendix~\ref{app:stopping} completes the calculation.
\end{proof}

\section{Discussion}\label{sec:discussion}

On \(K_{2,3}\) all five vertices lie on shortest cycles. A bound
based only on cycle length treats them alike. Deleting the root
distinguishes them immediately. A cycle survives exactly when the
deleted root has degree two. Under Gaussian observations with equal positive
couplings, these three vertices account for the entire leading
term in the expected number of extra errors.

In binary image restoration, a fourth-order error can affect the
confidence assigned to a pixel.
The part of that error due to a square through the pixel vanishes
at a tie. As a result, the range of observations in which BP can
change the decision is narrower than the probability error bound
suggests. Within that range the two spins are nearly equally
probable, so a wrong decision adds little to the expected number of
misclassified pixels.

The uniform remainder in Theorem~\ref{thm:grid} permits averaging
over the entire image, including boundary sites. In particular,
\[
 \frac{1}{|V|}\sum_{o\in V}\risk_o
    =\frac{f_\sigma\eps^{10}}{2|V|}\sum_{o\in V}\E_0 K_o^2
      +O(\eps^{11}).
\]
This is the extra loss relative to the Bayes rule. The noise
itself can still produce many errors. Five updates capture the
leading loss wherever the fifth-order displacement is present.
At a site where it vanishes, the iteration count needed to reproduce
the first nonzero term depends on the walks omitted by the update.

Two issues remain open. The expansion gives no numerical range of
couplings on which its leading term has a prescribed relative
accuracy. Figure~\ref{fig:finite} concerns a single graph, and the small
ratio in \eqref{eq:ratio} illustrates why a relative bound must
account for cancellations. An explicit remainder in terms of the local
weights would help determine that range.

A second problem is to
characterize, for fixed signed couplings, the first nonzero term
when the minimum supports cancel. Such a characterization could
also give a local criterion for deciding when to stop BP.

\paragraph{Use of AI.}
OpenAI Codex contributed to the mathematical arguments, drafted and
revised the text, prepared the figures and numerical calculations,
and checked the proofs. Gemini suggested extensions concerning the
noise variance and the six-pixel example. Claude provided feedback
on the exposition and the scope of the result on ties. Grok
commented on the presentation and layout.

\appendix
\section{A strict reversal with positive couplings}\label{app:reversal}

Here is an explicit realization of the sixth-order reversal in
Example~\ref{ex:roots}. On \(K_{2,3}\) take \(o,a\) to be the
degree-three vertices. Choose binary laws \(b_i\) with means
\[
 m_o=m=8x^6/27,\qquad m_a=b=1/3,\qquad m_i=0\quad(i\ne o,a),
 \qquad 0<x\le1/3.
\]
Use the right side of \eqref{eq:product} with \(\kappa_e=x\).
For \(j\in\{o,a\}\) put \(A_j^\pm=\atanh(x(1\pm m_j))\).
On an edge from \(j\) to an intermediate vertex \(i\), the factor
\(1+x(s_j-m_j)s_i\) is proportional to
\(\exp(\lambda_j s_j+\eta_j s_i+J_{ji}s_j s_i)\). Evaluating its
logarithm at the four spin pairs gives
\[
 \lambda_j=\frac14\log\frac{1-x^2(1-m_j)^2}{1-x^2(1+m_j)^2},
 \qquad \eta_j=\frac{A_j^--A_j^+}{2},\qquad
 J_{ji}=\frac{A_j^-+A_j^+}{2}.
\]
Thus the fields in \eqref{eq:model} are
\(h_j=\atanh m_j+3\lambda_j>0\) and \(h_i=\eta_o+\eta_a<0\).
Since \(0<\tanh J_{ji}\le4x/3\), the contraction constant is at
most \(8x/3\le8/9\).

The messages into \(j\) and \(i\) on this edge are \(-\lambda_j\)
and \(-\eta_j\), respectively. Indeed, they cancel the linear terms
in the full fields. In either cavity only the omitted edge's linear
term remains in addition to the field of the prescribed belief.
Averaging the factor \(1+x(s_j-m_j)s_i\) over either belief gives
one for each value of the other spin, verifying \eqref{eq:update}.

Summing over the three intermediate spins leaves
\((1+y\chi_o\chi_a)^3\) with \(y=x^2\) multiplying \(b_o b_a\).
With \(A=1-m^2\) and \(B=1-b^2\), expansion gives
\[
 \Lambda=1+3AB y^2+4mbAB y^3,\qquad
 M\Lambda=m-3mAB y^2-2b(1+m^2)AB y^3.
\]
Since \(bB y^3=m\), we obtain
\[
              M=-m+\frac{4m^3-2m^5}{\Lambda}<0<m .
\]
The inequality follows from \(\Lambda>1\) and \(0<m<1/2\).
As \(x\downarrow0\), the contraction constant tends to zero
while the decisions remain strictly opposite.

\section{The first omitted walks on six pixels}\label{app:stopping}

We complete the proof of Proposition~\ref{prop:ladder} for the
middle column in Figure~\ref{fig:ladder}. Let \(o\) be the top middle
vertex and \(a\) the bottom middle vertex. Put
\(K=-2z_a\prod_{i\ne o}v_i\). The displacement at convergence is
\(\delta=h_b-h_*=\eps^7 K+O(\eps^8)\).

\smallskip
\noindent\emph{The first omitted term.}
Evaluate all messages at the fixed point threshold \(h_b\).
Let \(D^{(t)}_{i\to j}\) be the fixed point message minus the
message after \(t\) updates. Since all cavity fields are
\(h_i+O(\eps)\), the update \eqref{eq:update} and the mean value
theorem give, uniformly in the fields,
\[
 D^{(0)}_{i\to j}=\eps z_i+O(\eps^2),\qquad
 D^{(t+1)}_{i\to j}
   =\bigl(\eps v_i+O(\eps^2)\bigr)
     \sum_{\substack{l\sim i\\l\ne j}}D^{(t)}_{l\to i}.
\]
Starting with an incoming edge at \(o\), each substitution extends
the walk by one edge, excluding the edge just used. After \(k\)
substitutions the \(k\) multipliers supply the internal factors
\(v_{i_j}\), and \(D^{(0)}\) supplies the terminal \(z_{i_{k+1}}\).
Thus for \(k=5,6\),
\[
 -U^{(k)}(h_b)=\sum_{i\sim o}D^{(k)}_{i\to o}
     =\eps^{k+1}W_{k+1}+O(\eps^{k+2}),\qquad
 W_n=\sum_{o=i_0,\ldots,i_n}z_{i_n}\prod_{j=1}^{n-1}v_{i_j},
\]
where the sum is over nonbacktracking walks. Each visit counts.
Since \(h_b=O(\eps)\), we set \(z_o=0\) and \(v_o=1\) in the
leading term. A walk ending at \(o\) contributes zero, but a walk
passing through \(o\) retains a factor of one. For example,
\(o,u,u',a,w',w,o\) contributes zero to \(W_6\). Extending it
to \(u\) contributes \(v_u v_{u'}v_a v_{w'}v_w z_u\) to \(W_7\).

Since \((U^{(k)})'=1+O(\eps)\) by \eqref{eq:slope}, the zero \(h_b^{(k)}\)
of \(U^{(k)}\) satisfies
\begin{equation}\label{eq:stopping}
 h_b^{(k)}-h_b=\eps^{k+1}W_{k+1}+O(\eps^{k+2}).
\end{equation}
Adding \(\delta\) gives the leading coefficients of \(h_b^{(k)}-h_*\),
\(W_6\) at order six for \(k=5\) and \(K+W_7\) at order seven for \(k=6\).

\smallskip
\noindent\emph{Counting the walks.}
Put \(P=v_u v_{u'}\) and \(Q=v_w v_{w'}\). For each last step
\(x\to y\), let \(C_{xy}\) sum the internal products
\(\prod_{j=1}^5 v_{i_j}\) over six-step walks with that last step.
Up to exchanging \(u,u'\) with \(w,w'\), the complete list is
\[
 \begin{array}{cll}
 \toprule
 \text{Last step}&\text{Walks from }o&C_{xy}\\
 \midrule
 u\to u' & (o,u,u',a,o,u,u')\quad (o,w,w',a,o,u,u')\quad (o,a,w',w,o,u,u')
          & v_a v_u(P+2Q)\\
 a\to u' & (o,a,u',u,o,a,u')\quad (o,a,w',w,o,a,u')
          & v_a^2(P+Q)\\
 w\to o  & (o,u,u',a,w',w,o) & v_a P Q\\
 \bottomrule
 \end{array}
\]
Thus \(W_6=(C_{uu'}+C_{au'})z_{u'}+(C_{ww'}+C_{aw'})z_{w'}\).
It is positive when \(h_{u'},h_{w'}>0\), an event of probability
\(1/4\) at zero coupling. To form
\(W_7\), multiply each \(C_{xy}\) by \(v_y\sum_{j\sim y,\,j\ne x}z_j\).
In particular, both walks ending at \(o\) can now reach \(a\).
Collecting terms gives
\[
 W_7=v_a\bigl[(P^2+6PQ+Q^2)z_a+PQ(z_u+z_w)
                  +v_a(P+Q)(v_{u'}z_u+v_{w'}z_w)\bigr].
\]
Since \(K=-2v_a P Q z_a\), the coefficient of \(z_a\) in \(K+W_7\)
is \(v_a(P^2+4PQ+Q^2)\ge6v_a P Q\). All coefficients are even in
each field. Under \(\E_0\) the fields are independent and symmetric,
so the three terms in \(z_a,z_u,z_w\) are pairwise orthogonal.
The last two have positive second moments. Consequently
\[
 \E_0[(K+W_7)^2]>36\,\E_0[(v_a P Q z_a)^2]=9\,\E_0 K^2.
\]
By Lemma~\ref{lem:transfer}, five updates give order twelve. For six
updates, the ratio of risks tends to the ratio of the second moments
of \(K+W_7\) and \(K\).

\section{Numerical integration for a single square}\label{app:numerics}

Figure~\ref{fig:finite} uses the square \(a,b,c,d,a\) with the
additional edge \(oa\), \(t_e=\eps\) and \(\sigma=2\). We evaluate
the small excess risk directly by \eqref{eq:risk-int}. Subtracting
two error rates would lose accuracy.

Let \(\nu\) be the product of the four zero-coupling field laws
in \eqref{eq:X}. Given these fields, let \(B\) be the independent
spin law on the square with means \(z_i=\tanh h_i\). Write
\[
 R(s)=\prod_{ij\in E(C)}(1+\eps s_i s_j),\qquad
 T=\E_B R,\qquad q_0=\eps\,\E_B[s_a R]/T,
\]
where \(C\) is the square. The law of the four fields has density
\(T/(1+\eps^4)\) relative to \(\nu\). Indeed, summing out the leaf
spin removes the factor on \(oa\). The empty set and the full square
are the only even edge sets in the remaining prior, giving the
normalization \(1+\eps^4\). The conditional mean of the root spin
before observing it is \(q_0\), so \(h_*=-\atanh q_0\).

For the five-step threshold \(h_b\), apply \eqref{eq:update} from
zero with \(h_o=0\) and take the negative of the field sent from
\(a\) to \(o\). This incoming message is independent of \(h_o\)
because a nonbacktracking return from \(o\) takes at least six
steps. The conditional density of \(h_o\) is
\[
 f_\sigma e^{-\sigma^2 h^2/2}(\cosh h+q_0\sinh h).
\]
Multiplication by \(|\tanh(h-h_*)|\) and the substitution
\(h=h_*+u\delta\), \(\delta=h_b-h_*\), give
\[
 \risk_o^{(5)}=
 \int \frac{T}{1+\eps^4}\,f_\sigma\sqrt{1-q_0^2}
 \int_0^1 e^{-\sigma^2(h_*+u\delta)^2/2}
                   \delta\sinh(u\delta)\,du\,d\nu .
\]
For each field we used 28-point Gauss--Hermite quadrature for
\(N(0,\sigma^{-2})\), weighted by
\(e^{-1/(2\sigma^2)}\cosh h\), and a five-point Gauss--Legendre
rule on \([0,1]\). Repeating the calculation with 20 and three points,
respectively, changed the seven scaled values by at most
\(1.7\times10^{-7}\). This difference measures sensitivity to the
quadrature orders and provides no rigorous error bound.

\end{document}